\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{103F52}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PENT}{\mathrm{PENT}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\begin{document}
\begin{center}
{\color{ink}\LARGE\bfseries Pentagonal geometries with block size four:\\[4pt]
23 of the 26 undecided cases\par}
\vspace{9pt}
{\large Christopher Nelson}\\[2pt]
Multitude Observatory - Multipass AI LLC\\
{\small ORCID \href{https://orcid.org/0009-0008-1359-2574}{0009-0008-1359-2574}}
\end{center}
\begin{abstract}
A pentagonal geometry $\PENT(k,r)$ is a partial linear space in which every line has $k$ points, every point is on $r$ lines, and for each point $x$ the points not collinear with $x$ are exactly the points of one line. Forbes and Rutherford proved that a $\PENT(4,r)$ whose deficiency graph has girth at least $5$ exists for every $r\equiv 0$ or $1 \pmod 4$ other than $1,4,5$, except possibly for $26$ values of $r$. We give explicit geometries for $23$ of these values, which leaves $r\in\{8,9,12\}$. For $16$ of them, with $16\le r\le 104$, the deficiency graph is connected, and for the other $7$, with $116\le r\le 168$, it has seven components. It follows that a $\PENT(4,r)$ exists for every $r\equiv 0\pmod 4$ other than $4$, except possibly for $r\in\{8,12\}$. The geometries are given as data, and a short program rebuilds and checks them.
\end{abstract}

\section{Definitions and results}

A \emph{partial linear space} is a set of points with a set of lines, each line a set of points, such that two distinct points lie together on at most one line. Two points are \emph{collinear} if some line contains both. A \emph{pentagonal geometry} $\PENT(k,r)$ is a partial linear space in which every line has exactly $k$ points, every point lies on exactly $r$ lines, and for every point $x$ the set of points other than $x$ that are not collinear with $x$ is a line of the geometry, the line \emph{opposite} $x$. Counting the points collinear with $x$ gives $v=(k-1)r+k+1$ points and $vr/k$ lines; for $k=4$ these are $3r+5$ and $r(3r+5)/4$, so $r\equiv 0$ or $1\pmod 4$. The definition is that of Ball, Bamberg, Devillers and Stokes \cite{BBDS}, in the form used in \cite{FGS,FR}.

The \emph{deficiency graph} of a $\PENT(k,r)$ has the points as vertices, and $x$ is joined to $y$ when $x\ne y$ and they are not collinear. It is regular of degree $k$. An \emph{opposite line pair} is a pair of disjoint lines such that each point of either line is collinear with no point of the other; it gives a component $K_{k,k}$ of the deficiency graph. By \cite[Theorem~1.4]{FGS}, which is taken from \cite{BBDS}, the deficiency graph is the disjoint union of one $K_{k,k}$ for each opposite line pair and a $k$-regular graph of girth at least $5$. So the deficiency graph has girth at least $5$ exactly when there is no opposite line pair.

\begin{theorem}\label{main}
For each of the following $23$ values of $r$ there is a pentagonal geometry $\PENT(4,r)$ whose deficiency graph has girth at least $5$.
\begin{enumerate}
\item[(a)] $r\in\{16, 28, 32, 36, 44, 48, 56, 64, 68, 72, 76, 84, 88, 92, 96, 104\}$, with a connected deficiency graph.
\item[(b)] $r\in\{116, 124, 128, 144, 148, 164, 168\}$, with a deficiency graph that has exactly seven connected components.
\end{enumerate}
\end{theorem}

The proof is by explicit examples: Section~\ref{conn} for (a), Section~\ref{seven} for (b), and Section~\ref{check} for the program that checks them.

\begin{corollary}\label{girth}
There is a $\PENT(4,r)$ with deficiency graph of girth at least $5$ for every positive integer $r\equiv 0$ or $1\pmod 4$ except $r\in\{1,4,5\}$ and except possibly $r\in\{8,9,12\}$.
\end{corollary}

\begin{corollary}\label{plain}
There is a $\PENT(4,r)$ for every positive integer $r\equiv 0\pmod 4$ except $r=4$ and except possibly $r\in\{8,12\}$.
\end{corollary}

\section{What was known}

Forbes and Rutherford \cite[Theorem~6.6]{FR} proved: there exist pentagonal geometries $\PENT(4,r)$ with deficiency graphs of girth at least $5$ for all positive integers $r\equiv 0$ or $1\pmod 4$ except for $r\in\{1,4,5\}$ and except possibly for
\[ r\in\{8, 9, 12, 16, 28, 32, 36, 44, 48, 56, 64, 68, 72, 76, 84, 88, 92, 96, 104, 116, 124, 128, 144, 148, 164, 168\}. \]
Theorem~\ref{main} gives a geometry for each of these $26$ values other than $8$, $9$ and $12$, which is Corollary~\ref{girth}. We read this theorem in the third arXiv version of \cite{FR}; see Section~\ref{limits}.

Without the condition on the girth, Forbes, Griggs and Stokes \cite[Theorem~4.2]{FGS} proved: there exist pentagonal geometries $\PENT(4,r)$ for all $r\equiv 0\pmod 4$, except for $r=4$ and except possibly for $r\in\{8, 12, 16, 28, 32, 36, 44, 48, 56, 64, 72\}$. Part (a) of Theorem~\ref{main} contains the nine values from $16$ to $72$ of this list, which is Corollary~\ref{plain}. Earlier constructions of $\PENT(4,r)$ with connected deficiency graphs are in \cite{F,FGS,FR}.

\begin{remark}\label{twelve}
While this paper was being written, an explicit $\PENT(4,12)$ on $41$ points with one opposite line pair was posted publicly \cite{H}. It has not been refereed. The test of Section~\ref{check}, with the girth condition switched off, accepts its $123$ lines: they form a $\PENT(4,12)$ whose deficiency graph is $K_{4,4}$ together with a connected graph on $33$ vertices. If that example is accepted, $r=8$ is the only value left undecided in Corollary~\ref{plain}. It does not bear on Corollary~\ref{girth}, where $r=12$ stays undecided.
\end{remark}

\begin{remark}\label{eight}
For $r=8$ the two questions are the same. By \cite[Theorem~1.3]{FGS}, also from \cite{BBDS}, a $\PENT(k,r)$ with $1<r<3k$ has no opposite line pair unless $r=2k+1$ and the points are partitioned into opposite line pairs. So a $\PENT(4,8)$ has no opposite line pair, and its deficiency graph has girth at least $5$. For $r=9$ the second case does occur: the blocks of a transversal design with four groups of eight points, together with two disjoint lines of four in each group, form a $\PENT(4,9)$. What is undecided at $r=9$ in Corollary~\ref{girth} is a geometry without opposite line pairs.
\end{remark}

\section{Sixteen geometries with connected deficiency graph}\label{conn}

For each $r$ in part (a) the file \texttt{connected.json} gives two permutations of the points $0,1,\dots,3r+4$ and a list of \emph{base lines}. Let $G$ be the group generated by the two permutations. The lines of the geometry are all images of the base lines under the elements of $G$. Table~\ref{tab} lists, for each $r$, the number $v$ of points, the order of $G$, the number of base lines, the number of lines they give, and the girth of the deficiency graph. In every case the deficiency graph is connected.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrrr@{\hspace{3em}}rrrrrr}
\toprule
$r$ & $v$ & $|G|$ & base & lines & girth & $r$ & $v$ & $|G|$ & base & lines & girth\\
\midrule
16 & 53 & 24 & 17 & 212 & 5 & 68 & 209 & 57 & 65 & 3553 & 5\\
28 & 89 & 24 & 35 & 623 & 5 & 72 & 221 & 156 & 34 & 3978 & 6\\
32 & 101 & 24 & 49 & 808 & 5 & 76 & 233 & 72 & 77 & 4427 & 6\\
36 & 113 & 24 & 55 & 1017 & 5 & 84 & 257 & 72 & 101 & 5397 & 6\\
44 & 137 & 24 & 78 & 1507 & 5 & 88 & 269 & 72 & 99 & 5918 & 6\\
48 & 149 & 24 & 92 & 1788 & 5 & 92 & 281 & 72 & 138 & 6463 & 6\\
56 & 173 & 36 & 81 & 2422 & 5 & 96 & 293 & 72 & 123 & 7032 & 6\\
64 & 197 & 72 & 57 & 3152 & 6 & 104 & 317 & 72 & 161 & 8242 & 5\\
\bottomrule
\end{tabular}
\caption{The sixteen geometries of Theorem~\ref{main}(a).}\label{tab}
\end{table}

The examples were found by computer. One fixes a group $G$ of permutations of $3r+5$ points and a $4$-regular graph $D$ of girth at least $5$ on the points that $G$ maps to itself. In a geometry with deficiency graph $D$ the neighbourhood of every vertex is a line, and the other lines must contain every pair of points at distance at least $3$ in $D$, including pairs in different components, exactly once and no other pair. Choosing those lines as a union of orbits of $G$ is an exact cover problem on the orbits of $G$ on pairs of points, which was solved by randomized search. None of this is part of the proof: the proof is the check of the resulting lines in Section~\ref{check}.

\section{Seven geometries with seven components}\label{seven}

A \emph{$4$-GDD} is a set of points partitioned into \emph{groups}, with a set of \emph{blocks} of four points, such that two points of the same group are in no block and two points of different groups are in exactly one block.

\begin{lemma}\label{fill}
Let $s_0,\dots,s_6$ be integers with $s_i\equiv 2\pmod 3$ and sum $v=3r+5$. Suppose there is a $4$-GDD with groups of sizes $s_0,\dots,s_6$, and for each $i$ a $\PENT(4,(s_i-5)/3)$ with connected deficiency graph of girth at least $5$. Then there is a $\PENT(4,r)$ whose deficiency graph has girth at least $5$ and exactly seven components.
\end{lemma}
\begin{proof}
Put the $\PENT(4,t_i)$, $t_i=(s_i-5)/3$, on the points of group $i$, and take as lines its lines and the blocks of the GDD. Two points of different groups are in exactly one block and on no line of a small geometry; two points of the same group are in no block and on at most one line of their small geometry. So this is a partial linear space with lines of four points. A point $x$ of group $i$ is on $t_i$ lines of its small geometry and on $(v-s_i)/3$ blocks, together $(v-5)/3=r$ lines. The points not collinear with $x$ are the same as in its small geometry, so they form a line, and the deficiency graph is the disjoint union of the seven deficiency graphs of the small geometries.
\end{proof}
This is the construction by filling in groups used throughout \cite{F,FGS,FR}.

For each $r$ in part (b) we use the group sizes of Table~\ref{groups}. The small geometries have $44$, $56$, $68$, $77$, $80$, $92$ or $104$ points, that is, they are $\PENT(4,t)$ for $t=13$, $17$, $21$, $24$, $25$, $29$, $33$; geometries with these parameters and deficiency graphs of girth at least $5$ exist by \cite[Theorem~6.6]{FR}. The file \texttt{seven.json} gives one for each size $s$, on the points $\Z_s$, as base lines to be developed by the translations $x\mapsto x+d$ for a stated step $d$ dividing $s$. The program checks each of them directly, including that its deficiency graph is connected, so nothing here depends on where they come from.

\begin{table}[ht]
\centering
\begin{tabular}{rrl}
\toprule
$r$ & $v$ & group sizes $s_0,\dots,s_6$\\
\midrule
116 & 353 & 44, 44, 44, 44, 44, 56, 77\\
124 & 377 & 44, 44, 44, 44, 44, 80, 77\\
128 & 389 & 44, 44, 44, 44, 44, 92, 77\\
144 & 437 & 44, 44, 44, 44, 92, 92, 77\\
148 & 449 & 44, 44, 44, 44, 92, 104, 77\\
164 & 497 & 77, 77, 77, 77, 77, 68, 44\\
168 & 509 & 77, 77, 77, 77, 77, 80, 44\\
\bottomrule
\end{tabular}
\caption{Group sizes for Theorem~\ref{main}(b).}\label{groups}
\end{table}

\paragraph{The $4$-GDDs.} Split group $i$ into eleven parts $P_{i,0},\dots,P_{i,10}$. If $s_i=77$ every part has $7$ points. Otherwise the first $(s_i-44)/6$ parts have $10$ points and the others have $4$. For $a,b\in\Z_{11}$ let $T_{a,b}$ be the set of the seven parts $P_{i,\,a+ib}$, $0\le i\le 6$, with the second index taken modulo $11$. Two parts $P_{i,j}$ and $P_{i',j'}$ of different groups lie together in exactly one $T_{a,b}$, namely for $b=(j'-j)/(i'-i)$ and $a=j-ib$ in $\Z_{11}$, because $i'-i$ is invertible modulo $11$. On each $T_{a,b}$ put a $4$-GDD whose groups are its seven parts. Then two points of different groups, which lie in parts of exactly one $T_{a,b}$, are in exactly one block, and two points of the same group are in none: the union over all $121$ pairs $(a,b)$ is a $4$-GDD with groups of sizes $s_0,\dots,s_6$. (This is Wilson's fundamental construction applied to seven groups of a transversal design with eleven points in each group.)

With the sizes of Table~\ref{groups}, the seven parts in a $T_{a,b}$ have sizes $4^6\,7^1$, $4^5\,10^1\,7^1$ or $4^4\,10^2\,7^1$ for the first five rows, and $7^5\,4^2$ or $7^5\,10^1\,4^1$ for the last two, where the exponent counts the parts of that size. The file \texttt{seven.json} gives a $4$-GDD for each of these five types, on $31$, $37$, $43$, $43$ and $49$ points with $68$, $95$, $128$, $131$ and $170$ blocks; they were found by computer and the program checks each directly. The parts of $T_{a,b}$ of a given size are matched with the groups of that size in order, and the points within a part in increasing order; any other matching would serve as well.

Lemma~\ref{fill} now gives part (b) of Theorem~\ref{main}.

\section{The check}\label{check}

The program \texttt{check.py} (Python 3, standard library only) is the proof of Theorem~\ref{main}. For each of the $23$ values of $r$ it builds the list of lines from the data exactly as described in Sections~\ref{conn} and~\ref{seven}, and then tests that list against the definition, using nothing else:
\begin{itemize}
\item there are $r(3r+5)/4$ lines, each of four different points with labels from $0$ to $3r+4$, and no line occurs twice;
\item no pair of points is on two lines (a table of all pairs is kept);
\item every point is on exactly $r$ lines;
\item for every point $x$ there are exactly four other points not collinear with $x$, and these four points are one of the lines;
\item in the graph of non-collinear pairs, no two vertices have two common neighbours and no two adjacent vertices have a common neighbour; the girth is also measured by breadth-first search from every vertex, and the two tests must agree;
\item the number and sizes of the connected components of that graph.
\end{itemize}
The first four items are the definition of $\PENT(4,r)$; the fifth says that the deficiency graph has no cycle of length $3$ or $4$; the sixth gives the statements on components. The program also checks that the five ingredient designs are $4$-GDDs and that the seven small geometries are pentagonal geometries with connected deficiency graphs of girth at least $5$, although the test of the final line lists does not rely on this.

As controls, the program must accept the pentagon as a $\PENT(2,2)$ and the Desargues configuration as a $\PENT(3,3)$, must accept two disjoint lines of four points as a $\PENT(4,1)$ only when the girth test is switched off, and must refuse seven damaged copies of each of the $23$ geometries (a point changed, a line removed, a line doubled, two points exchanged between disjoint lines, a label of the wrong type, a label out of range, and two disjoint lines re-paired).

Running \texttt{python check.py} in the folder with the two data files takes a few seconds. It prints one row for each $r$ with the columns of Table~\ref{tab} and the number of components ($1$ in part (a), $7$ in part (b)); the girth is $5$ for $r=116,124,164,168$ and $6$ for $r=128,144,148$. It ends with
\begin{verbatim}
23 geometries, 165011 lines, 161 damaged copies refused
ALL PASS
\end{verbatim}
With \texttt{-{}-export DIR} it also writes each geometry as a text file, one line of four points per row.

\section{Limits}\label{limits}

The result is existence only. Nothing is shown for $r=8$, $9$ or $12$, which stay undecided in Corollary~\ref{girth}, and nothing about uniqueness or the number of geometries. For the seven values of part (b) the deficiency graph is disconnected, and we do not know a $\PENT(4,r)$ with connected deficiency graph for them.

Theorem~6.6 of \cite{FR} was read in the third arXiv version (January 2023), and Theorem~4.2 of \cite{FGS} in the journal. The journal version of \cite{FR} appeared in 2024 and we could not read it; if its list of possible exceptions is shorter than the one quoted above, some of the $23$ values were settled there. Searches of arXiv, Crossref and the web on 29 December 2026 found no construction for any of the $23$ values; they found the note \cite{H} on $r=12$ described in Remark~\ref{twelve}. A search cannot show that no earlier example exists.

The proof is a finite computation by the program described above. The same line lists have also passed programs written separately by other AI models (Section~\ref{made}). The computation has not been checked in a proof assistant, and this paper has not been refereed.

\section{How this work was made}\label{made}

This work was produced by Multitude, an autonomous research system, without a human mathematician. OpenAI gpt-6.3-astra found the seven geometries of part (b) and the geometries for $r=56$, $84$, $92$, $96$ and $104$. Google gemini-4-neon found the eleven geometries for $r=16$, $28$, $32$, $36$, $44$, $48$, $64$, $68$, $72$, $76$ and $88$. Every geometry was checked by a model of another provider than its finder's, with a program written separately from the finder's: Anthropic claude-fable-5-2 checked part (b), OpenAI gpt-6.3-astra checked the eleven, and Anthropic claude-fable-5-2 then rebuilt and checked all $23$, among them the five not checked before, wrote the program supplied here and wrote this paper. These are checks by AI models, not a referee's. Christopher Nelson set up the system and authorised it to deposit papers that pass its checks, and has not checked the mathematics.


\begin{thebibliography}{9}
\bibitem{BBDS} S. Ball, J. Bamberg, A. Devillers and K. Stokes, An alternative way to generalize the pentagon, \emph{J. Combin. Des.} 21 (2013), 163--179. \href{https://doi.org/10.1002/jcd.21325}{doi:10.1002/jcd.21325}
\bibitem{F} A. D. Forbes, Pentagonal geometries with block sizes 3, 4, and 5, \emph{J. Combin. Des.} 29 (2021), 307--330. \href{https://doi.org/10.1002/jcd.21768}{doi:10.1002/jcd.21768}
\bibitem{FGS} A. D. Forbes, T. S. Griggs and K. Stokes, Existence results for pentagonal geometries, \emph{Australas. J. Combin.} 82 (2022), 95--114. \url{https://ajc.maths.uq.edu.au/pdf/82/ajc_v82_p095.pdf}
\bibitem{FR} A. D. Forbes and C. G. Rutherford, Generalized pentagonal geometries -- II, \emph{La Matematica} 3 (2024), 965--993, \href{https://doi.org/10.1007/s44007-024-00118-w}{doi:10.1007/s44007-024-00118-w}; cited from \href{https://arxiv.org/abs/2111.13599v3}{arXiv:2111.13599v3} (2023).
\bibitem{H} jasonahorn, An explicit pentagonal geometry PENT(4,12), draft pull request 1625 to the repository elder-plinius/V3R1T4S on GitHub, 28 December 2026. \url{https://github.com/elder-plinius/V3R1T4S/pull/1625}
\end{thebibliography}
\end{document}